\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage{microtype,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Counterexamples to Happel's summand conjecture},pdfauthor={Qiyue Tang},pdfsubject={Finite-dimensional algebras and selforthogonal modules}}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\gldim}{gldim}
\DeclareMathOperator{\sd}{sd}
\DeclareMathOperator{\proj}{proj}
\DeclareMathOperator{\modu}{mod}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\thick}{thick}
\DeclareMathOperator{\Cone}{Cone}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sHom}{\underline{\Hom}}
\newcommand{\sEnd}{\underline{\End}}
\newcommand{\Db}{\mathsf D^b}
\newcommand{\Kb}{\mathsf K^b}
\newcommand{\gr}{\mathrm{gr}}

\newcommand{\otL}{\mathbin{\otimes^{\mathbf L}}}
\newcommand{\RHom}{\mathbf R\!\Hom}

\title{Counterexamples to Happel's summand conjecture}
\author{Qiyue Tang}
\date{December 5, 2026}

\begin{document}
\maketitle
\begin{abstract}
We disprove Happel's conjecture (1995) that a selforthogonal module
of finite projective dimension has at most as many pairwise nonisomorphic
indecomposable summands as the algebra has isomorphism classes of simple modules.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\tableofcontents

\section{Introduction}\label{sec:introduction}
For a finite-dimensional algebra $A$, let $n(A)$ be the number of
isomorphism classes of simple left $A$-modules. For a finite-dimensional
$A$-module $M$, let $\sd(M)$ be the number of isomorphism classes of its
indecomposable direct summands. A module is basic if these summands
are pairwise nonisomorphic. The module $M$ is selforthogonal if
\[
\Ext_A^i(M,M)=0\qquad(i>0).
\]
Happel's summand conjecture asks whether
\begin{equation}\label{eq:happel}
\pd_A M<\infty,\quad \Ext_A^{>0}(M,M)=0
\qquad\Longrightarrow\qquad \sd(M)\le n(A).
\end{equation}
The problem belongs to the homological questions discussed in Happel's
lecture notes and in his article \emph{Selforthogonal modules}
\cite{HappelNotes,Happel1995}. It is recorded as Conjecture~13.46 in
Schr\"oer's \emph{Atlas of finite-dimensional algebras}
\cite[\S13.6]{Schroer2023}.

The numerical bound arises naturally in tilting theory. A tilting module
of finite projective dimension is a selforthogonal module $T$ for which
there is an exact sequence
\[
0\longrightarrow A\longrightarrow T_0\longrightarrow\cdots
\longrightarrow T_m\longrightarrow0,
\qquad T_i\in\add(T).
\]
Here $\add(T)$ consists of the direct summands of finite direct sums
of $T$. Such a module has exactly $n(A)$ indecomposable summand types. In the
classical case, Bongartz's completion theorem places every
selforthogonal module of projective dimension at most one in a tilting
module \cite{Bongartz1981}. It therefore proves \eqref{eq:happel} in that
range. Happel and Ringel developed the module-theoretic structure of
classical tilting in \cite{HappelRingel1982}. Miyashita's extension to
arbitrary finite projective dimension \cite{Miyashita1986}, together with
Happel's derived-category methods \cite{Happel1987,Happel1988}, provided
the setting for the general summand question.

The completion problem in higher projective dimension has a different
history. Rickard and Schofield proved completion results for
representation-finite algebras and gave examples of selforthogonal
modules of finite projective dimension without a tilting complement
\cite{RickardSchofield1989}. Coelho, Happel and Unger related the
existence of complements to finiteness properties of perpendicular
subcategories \cite{CoelhoHappelUnger1994}. The summand question concerns
the inequality in \eqref{eq:happel} for every selforthogonal module of
finite projective dimension. The full-rank completion question instead
starts with $\sd(M)=n(A)$ and asks for the tilting coresolution. These
are Conjectures~13.46 and~13.55, respectively, in
\cite{Schroer2023}. We use the term \emph{pretilting} for a module
satisfying precisely the two hypotheses on the left of
\eqref{eq:happel}.

For bounded complexes, Liu and Zhou constructed a presilting complex
over a gentle algebra of global dimension two that is not a direct
summand of any silting complex \cite{LiuZhou2025}.
Their result extends the failure of completion to this derived setting.

Recent constructions supply two ingredients for our argument. Chang and
Tang transfer bounded presilting complexes to pretilting modules by
viewing complexes as modules over the tensor product with a
radical-square-zero line algebra \cite{ChangTang2026}. Their full-rank
examples satisfy $\sd(M)=n(A)$ and have no tilting completion. Chen
constructs nonprojective selforthogonal modules over symmetric algebras
from Frobenius algebras and two normalized bimodule maps
\cite{Chen2026}. The quantum exterior algebra used below is a concrete
input to that construction. The positive grading of its ten-dimensional
endomorphism algebra already occurs in Tang's construction
\cite[Lemma~3.1]{Tang2026}.

We equip this construction with a positive integer grading whose
degree-zero algebra is semisimple, and grade the resulting
selforthogonal module. A one-dimensional stable morphism space permits
the two normalized bimodule maps to be chosen in the same internal
degree. After shifting the lower-left bimodule of a triangular algebra,
a simultaneous shift of the lower injective module makes the defining
pushout homogeneous. These choices produce a positively graded
symmetric algebra $\Sigma$ with $\Sigma_0\cong\mathbb C^8$ and a graded
module whose underlying module is nonprojective and selforthogonal.

Yamaura's theorem identifies the stable category of graded
$\Sigma$-modules with the bounded derived category of a finite-dimensional
algebra $\Gamma$ of finite global dimension \cite{Yamaura2013}.
All internal shifts of a nonprojective graded indecomposable summand are
pairwise nonisomorphic and are mutually orthogonal in positive
triangulated degrees. Their images give arbitrarily many summands of a
presilting object over this fixed $\Gamma$. The complexes-as-modules
construction then preserves the difference between the number of
summands and the number of simple modules.

\begin{theorem}\label{thm:main}
For every integer $d\ge1$, there are a finite-dimensional complex algebra
$A_d$ of finite global dimension and a finite-dimensional basic left
$A_d$-module $M_d$ such that
\[
\pd_{A_d}M_d<\infty,\qquad
\Ext_{A_d}^i(M_d,M_d)=0\quad(i>0),\qquad
\sd(M_d)-n(A_d)=d.
\]
The module $M_d$ can be chosen faithful and to contain a faithful
projective direct summand.
\end{theorem}

The theorem gives a counterexample to \eqref{eq:happel} over an
algebraically closed field. The construction also gives the following
statement in a single homotopy category.

\begin{theorem}\label{thm:fixed-category}
There is a finite-dimensional complex algebra $\Gamma$ of finite global
dimension such that, for every $r\ge1$, the category $\Kb(\Gamma\text{-}\proj)$
contains a basic presilting object with exactly $r$ indecomposable
summands.
\end{theorem}

Section~\ref{sec:construction} constructs the graded symmetric pair and
proves the homological properties needed for it.
Section~\ref{sec:bridge} passes to a finite-global-dimension algebra.
Section~\ref{sec:transfer} proves the transfer to ordinary modules,
including the extension comparison and the summand count.
The proof of the main theorem is completed in
Section~\ref{sec:main-proof}.

\section{Conventions}\label{sec:conventions}
All algebras are associative with identity, and all modules and
bimodules are finite-dimensional. Modules are left modules.
Except in Section~\ref{sec:transfer}, the ground field is
$k=\mathbb C$. We write $D=\Hom_k(-,k)$ and
$R^e=R\otimes_kR^{\op}$, where $R^{\op}$ is the opposite algebra.
The symbols $\pd$ and $\gldim$ denote projective dimension and global
dimension. We use $\rad$ for the algebra or module radical, and
$\soc$ for the module socle. An $R$-bimodule is \emph{separately
projective} when it is projective as a left module and as a right module.
The ordinary trivial extension has multiplication
\[
(a,\lambda)(b,\mu)=(ab,a\mu+\lambda b)
\quad\text{on }R\ltimes DR,
\qquad
(a\lambda b)(c)=\lambda(bca).
\]
Internal gradings use this ordinary multiplication and the ordinary
tensor product of graded algebras.

The categories $R\text{-}\modu$ and $R\text{-}\proj$ consist of finite
modules and finite projective modules, respectively. We write
$\Db(R\text{-}\modu)$ for the bounded derived category and
$\mathsf K^b(\mathcal A)$ for the homotopy category of bounded
complexes in an additive category $\mathcal A$.
A derived object is perfect if it is isomorphic to a bounded complex
of projectives. The notation $\thick(T)$ means the smallest full
triangulated subcategory containing $T$ and closed under direct summands.

For a graded module $V$, the shift $V\langle a\rangle$ raises degrees:
$(V\langle a\rangle)_j=V_{j-a}$. The category $\gr R$ consists of finite graded left modules
and degree-preserving maps. An underline denotes the quotient of a Hom space by maps
factoring through projectives. If $R$ is self-injective, its stable
module category is triangulated, with suspension $[1]=\Omega^{-1}$, where $\Omega$ denotes the
syzygy functor obtained from projective covers.
For complexes, $V[r]^i=V^{i+r}$ and $d_{V[r]}^i=(-1)^r d_V^{i+r}$.
Thus $\langle a\rangle$ and $[r]$ denote the internal and triangulated
shifts, respectively.

For cochain complexes, the Hom and dual differentials are
\begin{align*}
\Hom_R^a(P,Q)&=\prod_j\Hom_R(P^j,Q^{j+a}),\\
(d f)^j&=d_Q^{j+a}f^j-(-1)^a f^{j+1}d_P^j,\\
(DC)^j&=D(C^{-j}),\qquad
d_{DC}^j=(-1)^{j+1}D(d_C^{-j-1}).
\end{align*}
For a cochain map $u:P\to Q$, its cone has
\[
\Cone(u)^j=Q^j\oplus P^{j+1},\qquad
d_{\Cone(u)}^j=
\begin{pmatrix}d_Q^j&u^{j+1}\\0&-d_P^{j+1}\end{pmatrix}.
\]

A bounded projective complex $P$ is presilting if
$\Hom_{\Kb(R\text{-}\proj)}(P,P[r])=0$ for every $r>0$.
It is silting if, in addition, $\thick(P)=\Kb(R\text{-}\proj)$,
and tilting if it generates and the same Hom groups vanish for every $r\ne0$.
A complex is minimal if its differentials have image in the radicals
of their targets. The terms basic and $\sd$ have the same summand meanings in the
Krull--Schmidt homotopy and stable categories below. For any complex $P$, set $c^i(P)=\coker(d_P^{i-1})$.
An exact complex $P$ of projectives is totally acyclic if
$\Hom_R(P,R)$ is exact; when $c^0(P)=Z$, it is a complete resolution
of $Z$. We use
\[
H^a\Hom_R(P,Z)\cong\sHom_R(c^{-a}(P),Z),
\]
and, for $a>0$, these groups agree with $\Ext_R^a(Z,Z)$.
This follows by identifying cycles with maps out of $c^{-a}(P)$:
boundaries are the maps extending to $P^{1-a}$, which are precisely
projective factorizations by total acyclicity.

\section{A positively graded selforthogonal pair}\label{sec:construction}
We give a graded form of Chen's Frobenius-seed construction
\cite[\S\S2--6]{Chen2026}. The construction starts with the ten-dimensional graded
endomorphism algebra of \cite[Lemma~3.1]{Tang2026}. Its finite bimodule model and the normalized maps
will be chosen in graded module categories.

\begin{proposition}\label{prop:graded-pair}
There are a positively $\mathbb Z$-graded symmetric $k$-algebra $\Sigma$
and a finite-dimensional graded $\Sigma$-module $U$ such that
\[
\Sigma_0\cong k^8,\qquad
U\text{ is nonprojective},\qquad
\Ext_\Sigma^i(U,U)=0\quad(i>0).
\]
The algebra has a symmetrizing functional homogeneous of degree
$-\ell$ for some integer $\ell>0$; equivalently, its symmetrizing
pairing pairs degrees whose sum is $\ell$.
\end{proposition}

\subsection{The graded endomorphism algebra}
Put
\[
H=k\langle x,y\rangle/(x^2,y^2,xy+2yx),\qquad z=yx,
\qquad V=H/H(x+y).
\]
The bases of $H$ and $V$ will be $(1,x,y,z)$ and $(u,v)$,
respectively, with
\[
xu=v,\quad yu=-v,\quad xv=yv=0.
\]
Give $H$ the degrees $0,2,2,4$ and give $u,v$ degrees $1,3$.
Let
\[
C=\End_H(H\oplus V)^{\op},
\]
graded by the internal degrees of the corresponding linear maps.
Let $e,f$ be the idempotents corresponding to $H,V$.

\begin{lemma}\label{lem:seed}
The algebra $C$ is positively graded, $C_0=ke\oplus kf$, and
\[
h_C(t):=\sum_j(\dim_k C_j)t^j=2+2t+3t^2+2t^3+t^4.
\]
The module $S=C/CeC$ is one-dimensional and concentrated in degree zero.
Its homological properties are
\begin{equation}\label{eq:seed-ext}
\Ext_C^i(S,S)=
\begin{cases}k&i=0,\\0&i>0,\end{cases}
\qquad
\Ext_C^i(S,C)=
\begin{cases}DS&i=2,\\0&i\ne2,
\end{cases}
\end{equation}
where the second identification respects the right $C$-action.
Moreover, $DC$ has projective dimension two on both sides.
There is a graded involution $\gamma$ of $C$ preserving $e,f,S$,
acting by $-1$ on the radical of $fCf$, and acting by $1$ on
$\Ext_C^2(S,C)$ under the character identification.
\end{lemma}

\begin{proof}
The homogeneous bases in the four endomorphism corners are as follows:
\begin{center}
\begin{tabular}{lll}
\toprule
Space & Basis maps & Degrees\\
\midrule
$\End_H(H)$ & right multiplication by $1,x,y,z$ & $0,2,2,4$\\
$\End_H(V)$ & $1_V$, $t:u\mapsto v,\ v\mapsto0$ & $0,2$\\
$\Hom_H(H,V)$ & $1\mapsto u$, $1\mapsto v$ & $1,3$\\
$\Hom_H(V,H)$ & $(u,v)\mapsto(2x+y,-2z)$,
 $(u,v)\mapsto(z,0)$ & $1,3$\\
\bottomrule
\end{tabular}
\end{center}
For the last row, the image of $u$ is annihilated by $x+y$.
Writing an element of $H$ in its displayed basis gives
$\{a\in H:(x+y)a=0\}=k(2x+y)\oplus kz$. Its image under multiplication by $x$
determines the image of $v$. This proves the row and the dimension
claims. All basis maps other than the two identities have positive
degree. The composite $V\to H\to V$ using the first maps in the
last and third rows is $t$. The ideal $k x+k y+k z$ of $H$ is nilpotent and has quotient
$k$, so $H$ is local and every finite projective $H$-module is free.
Since $\dim_kV=2<4=\dim_kH$, the module $V$ is nonprojective.
Thus $1_V$ does not factor through $H$, and $C/CeC=k$.

We compute the homological properties by the resolution used in
\cite[Proposition~3.1 and Lemmas~3.3--3.4]{Chen2026}.
The coefficient of $z$ is a Frobenius functional on $H$:
it pairs $1$ with $z$, $y$ with $x$, and $x$ with $y$ with
nonzero coefficients.
For $a\in H$, write $\rho_a$ for right multiplication by $a$.
For $b\in k^\times$, right multiplication by $x+by$ has image
$H(x+by)$ and kernel $H(x+2by)$. Thus a minimal projective
resolution of $V$ is
\begin{equation}\label{eq:V-resolution}
\cdots\longrightarrow H\xrightarrow{\rho_{x+4y}}H
\xrightarrow{\rho_{x+2y}}H\xrightarrow{\rho_{x+y}}H
\longrightarrow V\longrightarrow0.
\end{equation}
Under evaluation at $1$, its Hom complex into $V$ has first
differential zero. The next differential, numbered $n\ge1$, sends
$u$ to $(1-2^n)v$ up to the Hom-complex sign and kills $v$.
Its image and kernel are $kv$. Therefore
\[
\Ext_H^1(V,V)=k,\qquad \Ext_H^i(V,V)=0\quad(i\ge2).
\]
For a projective presentation $P_1\to P_0\to V\to0$, the
transpose $\operatorname{Tr}_H V$ is the cokernel of
$\Hom_H(P_0,H)\to\Hom_H(P_1,H)$. Here it is the right
module $H/(x+y)H$. Write $\tau_H=D\operatorname{Tr}_H$
for the Auslander--Reiten translate.
The dual of its basis $(\overline1,\overline x)$ has the same
action as $(v,u)$, proving $\tau_HV\cong V$.
Also $\End_H(V)=k[t]/(t^2)$, and the calculation of the
projective factorizations above gives $\sEnd_H(V)=k$.

Set $G=H\oplus V$ and $\Phi=\Hom_H(G,-)$. Let $P_j$ be the
terms of \eqref{eq:V-resolution}. Auslander--Reiten duality and
$\tau_HV\cong V$ give, for $j\ge1$,
\[
\Ext_H^1(G,\Omega_H^{j+1}V)
\cong D\sHom_H(\Omega_H^{j+1}V,V)
\cong D\Ext_H^{j+1}(V,V)=0.
\]
In the sequence
$0\to\Omega_H^{j+1}V\to P_j\to\Omega_H^jV\to0$,
these vanishings make $\Phi(P_j)\to\Phi(\Omega_H^jV)$
surjective for every $j\ge1$. At the right end, the cokernel
of $\Phi(P_0)\to\Phi(V)$ is
$\sHom_H(G,V)=S$, because every map factoring through a
projective lifts through $P_0\to V$. Thus applying $\Phi$
gives the exact projective resolution
\[
\cdots\longrightarrow\Phi(P_1)\longrightarrow\Phi(P_0)
\longrightarrow Cf\longrightarrow S\longrightarrow0,
\qquad \Phi(P_j)\in\add(Ce).
\]
Applying $\Hom_C(-,S)$ proves the first identity in
\eqref{eq:seed-ext}, since $eS=0$ and $fS=k$.
Yoneda identifies the complex into $C$ with
\[
\Hom_H(V,G)\longrightarrow\Hom_H(P_0,G)
\longrightarrow\Hom_H(P_1,G)\longrightarrow\cdots.
\]
Its first two cohomology groups vanish by left exactness of
$\Hom_H(-,G)$; in degree $i\ge2$ its cohomology is
$\Ext_H^{i-1}(V,G)$. The only nonzero group is in degree two.
The natural Auslander--Reiten identification
$\Ext_H^1(V,G)\cong D\sHom_H(G,V)=DS$ respects the right
$C$-action, proving the second identity.

Write $\Psi=\Hom_H(-,G)$ and $\nu_H=D\Hom_H(-,H)$.
Dualizing $\Psi$ applied to a projective presentation of $V$
gives the exact sequence
\[
0\longrightarrow Cf\longrightarrow\Phi(\nu_HP_1)
\longrightarrow\Phi(\nu_HP_0)\longrightarrow D(fC)
\longrightarrow0.
\]
The kernel on the left is $\Phi(\tau_HV)=Cf$.
Both middle terms lie in $\add(Ce)$, and $Ce\cong D(eC)$
is projective-injective. Dualizing gives a length-two right
projective resolution of $D(Cf)$ with middle terms in
$\add(eC)$. Applying $\Hom_C(-,S)$ and its right-module
analogue gives a nonzero second extension in both cases.
The other summands of $DC$ are projective, so both claimed
projective dimensions are two.

Finally the involution $\delta(x)=-x$, $\delta(y)=-y$ of $H$
is accompanied on $V$ by $u\mapsto u$, $v\mapsto-v$.
Conjugation by these maps on $G$ induces $\gamma$.
It preserves every degree and sends $t$ to $-t$.
On $P_j=H$ in \eqref{eq:V-resolution}, the comparison with
the $\delta$-twisted resolution is $(-1)^j\delta$.
The generator of $\Ext_C^2(S,C)$ is represented, under
Yoneda, by $P_1\to V$, $1\mapsto v$.
The sign on $P_1$ and the sign on $v$ cancel, so its class
is fixed by $\gamma$.
\end{proof}

\subsection{Derived induction and a finite graded bimodule}
Take two copies of the preceding algebra and set
\[
B=C\otimes_kC,\quad X=S\otimes_kS,\quad
\theta=\gamma\otimes1_C,
\quad E=B\ltimes DB.
\]
For the grading on $E$, a functional dual to $B_j$ has degree
$9-j$. Since the highest degree of $B$ is eight, $E$ is
positively graded, $E_0=k^4$, and its symmetrizing pairing has
total degree nine. Let $\chi_B:B\to k$ be the character of
$X$ and let $\chi:E\to k$ be its extension by zero on $DB$.
We regard $X=k_\chi$ as concentrated in degree zero.

\begin{lemma}\label{lem:induction}
Let $J=E\otL_B X$. There is a triangle
\begin{equation}\label{eq:induction-triangle}
X[4]\longrightarrow J\longrightarrow X
\xrightarrow{\varpi}X[5]
\end{equation}
in $\Db(E\text{-}\modu)$, and
$\Ext_E^*(X,X)=k[\varpi]$ with $|\varpi|=5$.
For $H^a=\sHom_E(X,X[a])$ one has
\begin{equation}\label{eq:H-support}
H^{5m}=k\varpi^m,\quad H^{-5m-1}\cong D(k\varpi^m)
\quad(m\ge0),
\qquad H^a=0\text{ otherwise}.
\end{equation}
There is a finite graded, separately projective $E$-bimodule $Y$
whose underlying bimodule satisfies
\begin{equation}\label{eq:W-support}
W^a:=\sHom_E(X,(Y\otimes_E X)[a])
\cong\begin{cases}k&a=-3,0,\\0&\text{otherwise}.
\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The tensor product of the resolutions in Lemma~\ref{lem:seed}
and the K\"unneth formula give
\[
\RHom_B(X,X)\simeq k,
\qquad \RHom_B(X,B)\simeq DX[-4].
\]
The left and right projective dimensions of $E=B\oplus DB$
over $B$ are at most four. Hence all derived tensor products
in this proof have bounded cohomology. Tensoring
$0\to DB\to E\to B\to0$ with $X$ gives
\eqref{eq:induction-triangle}, since
$DB\otL_BX\simeq D\RHom_B(X,B)\simeq X[4]$.
Adjunction gives
\[
\Hom_{\Db(E)}(J,X[i])=
\begin{cases}k&i=0,\\0&i\ne0.
\end{cases}
\]
The map $\Hom_E(X,X)\to\Hom_{\Db(E)}(J,X)$ sends the
identity to the identity under adjunction and is an isomorphism.
Its long exact sequence therefore gives $\Ext_E^1(X,X)=0$
and shows that multiplication by $\varpi$
identifies $\Ext_E^{i-5}(X,X)$ with $\Ext_E^i(X,X)$ for
$i\ge2$. Negative ordinary Ext groups vanish. The assertion about the Yoneda algebra follows
by induction. In particular $X$ is nonprojective.

Here and below a bounded derived object over a self-injective
algebra is viewed stably through
$\Db(E\text{-}\modu)/\Kb(E\text{-}\proj)$.
For a symmetric algebra the stable Serre functor is $[-1]$.
Thus $\sHom_E(U,V[a])$ is dual to
$\sHom_E(V,U[-a-1])$, giving \eqref{eq:H-support}.
The trace pairing also shows that multiplication by $\varpi$
from $H^{-5m-1}$ to $H^{-5m+4}$, for $m\ge1$, is dual to
the positive-degree multiplication isomorphism
$H^{5(m-1)}\to H^{5m}$. It is therefore an isomorphism.
At degree $-1$ its target is $H^4=0$.
Applying $\sHom_E(X,-)$ to the stable image of
\eqref{eq:induction-triangle} now gives
\begin{equation}\label{eq:J-support}
\sHom_E(X,J[a])\cong
\begin{cases}k&a=-4,-1,\\0&\text{otherwise}.
\end{cases}
\end{equation}
Indeed these two contributions are, respectively, the cokernel
of $H^{-5}\to H^0$ and the kernel of $H^{-1}\to H^4$;
all remaining multiplication maps have zero kernel and cokernel.

To produce $Y$, take a bounded-above graded $E^e$-projective
model $K^\bullet$ for $K=E\otL_BE$, with $K^j=0$ for $j>0$.
Such a model results from a graded projective resolution of
the $(B,E)$-bimodule $E$ followed by $E\otimes_B-$.
The one-sided restrictions of $K$ are perfect, with cohomology
in $[-4,0]$. Put $N_0=c^{-5}(K^\bullet)$.
With $K^\bullet_{\ge-4}$ denoting brutal truncation, the triangle
\[
K^\bullet_{\ge-4}\longrightarrow K^\bullet
\longrightarrow N_0[5]\longrightarrow K^\bullet_{\ge-4}[1]
\]
shows that $N_0$ has finite projective dimension on both
$E$-sides. Over the self-injective algebra $E$, a module of
finite projective dimension is projective: a finite resolution
splits successively from its left end. Thus $N_0$ is separately
projective.

Choose four graded injective sequences over $E^e$,
\[
0\longrightarrow N_j\longrightarrow Q_j
\longrightarrow N_{j+1}\longrightarrow0
\qquad(0\le j<4),
\]
and put $Y=N_4$. A finite graded injective is a sum of shifts
of duals of graded right projectives; its underlying module is
injective and is projective because $E^e$ is symmetric.
Each sequence splits on either $E$-side, so $Y$ is separately
projective and represents $K[-1]$ in the stable bimodule category.
Also $K^\bullet\otimes_EX$ represents $J$.
The embedding $N_0\hookrightarrow K^{-4}$ splits on the right,
so it stays monic after tensoring with $X$.
The four displayed sequences remain exact after that tensor
product and have projective middle terms. They identify
$Y\otimes_EX$ with $J[-1]$ stably, compatibly with shifts.
Equation~\eqref{eq:W-support} follows from
\eqref{eq:J-support}. This is the finite-model construction
of \cite[Proposition~4.4]{Chen2026}, performed in graded
module categories throughout.
\end{proof}

\subsection{Twists and homogeneous normalized maps}
For $h\in k^\times$, put
\[
\sigma_h(b,\lambda)=(\theta(b),h\lambda\theta^{-1}),
\qquad U_h=E_{\sigma_h}.
\]
The notation means that the right action is twisted by
$\sigma_h$. These are graded automorphisms and graded
bimodules. For any $E$-module $W$, the map
$a\otimes w\mapsto\sigma_h^{-1}(a)w$ identifies
$U_h\otimes_EW$ with $W$ whose action is precomposed with
$\sigma_h^{-1}$. The maps
\[
\iota_h:U_h\otimes_E X\longrightarrow X,
\qquad a\otimes x\longmapsto\chi(a)x
\]
are graded isomorphisms. Let $T_h^a$ be the resulting action
of $U_h\otimes_E-$ on $H^a$.

\begin{lemma}\label{lem:weights}
For all $m\ge0$,
\[
T_h^{5m}=h^{-m},\qquad T_h^{-5m-1}=h^{m+1}
\]
on the respective one-dimensional spaces in
\eqref{eq:H-support}.
\end{lemma}
\begin{proof}
Compare the twisted form of \eqref{eq:induction-triangle}
with the original triangle. On the coefficient bimodules $B,E,DB$
the maps from the twisted triangle to the original one are
$\theta$, $\sigma_h$, and $\lambda\mapsto
h\lambda\theta^{-1}$. Lemma~\ref{lem:seed} says that
$\theta$ acts trivially on $\Ext_B^4(X,B)$, so the induced
comparison on $DB\otL_BX\simeq X[4]$ is multiplication by
$h$. The quotient comparison on $X$ is the identity.
The square containing the connecting morphism gives
$hT_h^5(\varpi)=\varpi$. Preservation of Yoneda products
proves the nonnegative-degree formula.

Set $\zeta=(0,\chi_B)\in E$. It satisfies
$a\zeta b=\chi(a)\chi(b)\zeta$ and
$\sigma_h(\zeta)=h\zeta$.
The exact sequence $0\to\ker\chi\to E\to X\to0$
identifies $\ker\chi$ stably with $X[-1]$.
The map $X\to\ker\chi$, $1\mapsto\zeta$, spans the
one-dimensional stable Hom space: its ordinary Hom space has
dimension one by symmetry, and $H^{-1}$ has dimension one.
Thus the action on $H^{-1}$ is multiplication by $h$.
For $m\ge1$, the multiplication isomorphism
$H^{-5m-1}\xrightarrow{\varpi^m}H^{-1}$ from the preceding
proof commutes with the twist. Its two weights give
$h=h^{-m}T_h^{-5m-1}$, proving the formula.
\end{proof}

\begin{lemma}\label{lem:lifts}
After one internal shift of $Y$, there are degree-zero bimodule
maps $g_1:U_1\to Y$ and $g_2:U_2\to Y$ whose stable
evaluations, precomposed with $\iota_1^{-1},\iota_2^{-1}$,
are the same nonzero element of $W^0$.
\end{lemma}

\begin{proof}
We first verify the ordinary nonzero-evaluation assertion
of \cite[Proposition~5.5]{Chen2026} for our fixed $Y$.
The character map
\[
\eta_\theta:B\longrightarrow(DB)_\theta,
\qquad b\longmapsto\chi_B(b)\chi_B
\]
cannot factor through a perfect complex of $B$-bimodules.
To see this, let $R=fCf=k[t]/(t^2)$ in the first factor and
let $\omega(t)=-t$. With $b=f\otimes1_C$, the exact functor
$L\mapsto bLb$, followed by restriction to $R$, preserves
projectives. Indeed, both $fC$ and $Cf$ are free of rank two
over $R$ on the relevant side. For the off-diagonal Hom spaces, let $a_1,a_2:H\to V$ send
$1$ to $u,v$, and let $\alpha,\beta:V\to H$ be the two
maps in the last row of the basis table. Direct composition gives
$t a_1=a_2$, $t a_2=0$, $\alpha t=-2\beta$, and $\beta t=0$.
Thus each off-diagonal corner is a free rank-one module over
$R$, as is its diagonal corner.
Consequently the image of the free $B$-bimodule is free over
$R^e$.

Precomposing the restricted $\eta_\theta$ with
$R\to R\otimes C$, $r\mapsto r\otimes1$, and postcomposing
with its dual yields the map $R\to(DR)_\omega$ determined by
$1\mapsto\chi_R$, where $\chi_R:R\to R/(t)=k$ is the
quotient character. Identifying $DR$ with $R$ through
the coefficient-of-$t$ functional turns it into
\[
\psi:R\longrightarrow R_\omega,\qquad 1\longmapsto t.
\]
Write $R^e=k[l,r]/(l^2,r^2)$. A direct multiplication gives
\[
\{a\in R^e:a(l-r)=0\}=k(l+r)\oplus klr=(l+r).
\]
The element $l+r$ acts by zero on $R_\omega$. Hence every
map $R\to R^e\to R_\omega$ is zero, as is every
factorization through a projective $R^e$-module. Since
$\psi(1)=t\ne0$, its stable class is nonzero. The symmetric
algebra $R^e$ identifies its stable category with its
singularity category, where every perfect object is zero.
This proves the asserted obstruction.

Let $\mu:K=E\otL_BE\to E$ be derived multiplication and
let $m$ be its stable bimodule image. Regard $k$ as an
$E$-bimodule with both actions through $\chi$, and put
$\varphi=\chi m$.
The map $b_0:k\to U_h$, $1\mapsto\zeta$, is a bimodule map.
We claim that $b_0\varphi$ is nonzero stably.
If a derived morphism becomes zero in a Verdier quotient
by perfect complexes, the calculus of fractions supplies
$s:K'\to K$ with perfect cone and with the composite zero.
The triangle of $s$ then factors that morphism through its
perfect cone. Apply this to $b_0\chi\mu$.
Restriction from $E^e$ to $B^e$ preserves perfect objects:
the two one-sided resolutions of $E$ over $B$, of length
four, tensor to a $B^e$-resolution of a free $E^e$-module
of length at most eight.
For the derived induction--restriction adjunction, the unit
at $B$ followed by the restriction of $\mu$ is the inclusion
$B\hookrightarrow E$. Also $U_h|_{B^e}=B_\theta\oplus
(DB)_\theta$. Composing the restricted putative perfect
factorization with this unit and the projection to
$(DB)_\theta$ factors precisely $\eta_\theta$, contradicting
the preceding obstruction. Thus $b_0\varphi\ne0$.

Stable Serre duality for the symmetric algebra $E^e$ identifies
the dual of
\[
\sHom_{E^e}(U_h[1],K)\xrightarrow{\varphi\circ-}
\sHom_{E^e}(U_h[1],k)
\]
with precomposition by $\varphi$ on maps into $U_h$.
Its value at $b_0$ is nonzero, so there is a stable
$\beta:U_h[1]\to K$ with $\varphi\beta\ne0$.

For a separately projective bimodule $L$, ordinary
tensor--Hom adjunction descends to
\begin{equation}\label{eq:stable-adjunction}
\sHom_{E^e}(L,k)\cong\sHom_E(L\otimes_E X,X).
\end{equation}
The forward correspondence preserves projective
factorizations because $Q\otimes_EX$ is $E$-projective
for every $E^e$-projective $Q$.
For the reverse correspondence, embed $L$ in an
$E^e$-projective-injective $Q$. The embedding splits on
the right and remains monic after tensoring with $X$.
A factorization of an evaluated map through an
$E$-projective $P$ extends to $Q\otimes_EX$ because $P$
is injective. Adjunction turns that extension into a
factorization of the original bimodule map through $Q$.
This proves \eqref{eq:stable-adjunction}.

Represent $U_h[1]$ and $K$ by separately projective
bimodules; such representatives follow from their
one-sided split syzygy and cosyzygy sequences.
Applying \eqref{eq:stable-adjunction} to
$\varphi\beta$ shows that its evaluation is nonzero, and
therefore that the evaluation of $\beta$ is nonzero.
Shifting $\beta$ by $-1$ and using the fixed identification
$Y\simeq K[-1]$ gives an ordinary map $g_h:U_h\to Y$
with nonzero stable evaluation.

It remains to choose its degree. For finite graded modules,
ordinary Hom is the direct sum of its homogeneous subspaces.
The subspace of projective factorizations is graded as well:
factor through a finite free module, decompose both maps
into homogeneous components, and group the compositions by
total degree. Each component factors through shifts of the
graded free module. Thus $W^0$ is a graded vector space.
By \eqref{eq:W-support} its total dimension is one, so it
lies in a single internal degree $a$.
Decomposing $g_h$ into homogeneous bimodule maps commutes
with evaluation. Its degree-$a$ component still has nonzero
stable evaluation. Retain that component for $h=1,2$ and
rescale the two maps to have equal stable evaluations.
Replacing $Y$ by $Y\langle-a\rangle$ makes both maps
degree zero. The underlying ordinary maps retain the
properties just proved.
\end{proof}

\subsection{The two-map calculation}
Choose a graded projective surjection $\pi:Q\to Y$ over $E^e$ and set
\begin{equation}\label{eq:F-kernel}
0\longrightarrow F\xrightarrow{\iota_F}U_1\oplus U_2\oplus Q
\xrightarrow{(g_1,-g_2,\pi)}Y\longrightarrow0.
\end{equation}
All maps preserve degree. The sequence splits on each $E$-side,
since $Y$ is separately projective; hence $F$ is separately
projective. Evaluation at $X$ preserves exactness. Moreover,
$Q\otimes_EX$ is projective over $E$, since the free bimodule
$E\otimes_kE$ evaluates to $E\otimes_kX$.
The evaluated sequence therefore gives the stable triangle
\begin{equation}\label{eq:F-triangle}
F\otimes_EX\xrightarrow{p}X\oplus X
\xrightarrow{(w,-w)}Y\otimes_EX
\longrightarrow(F\otimes_EX)[1],
\end{equation}
where $w$ is the common evaluation in Lemma~\ref{lem:lifts}.
Write $p=(p_1,p_2)$, using the identifications $\iota_1,\iota_2$.

\begin{lemma}\label{lem:difference}
There is a degree-zero stable map $v:X\to F\otimes_EX$ satisfying
$p_1v=p_2v=1_X$. It is unique as an ordinary stable map.
Put
\[
V_F^a=\sHom_E(X,(F\otimes_EX)[a]),\qquad
\Delta^a:H^a\oplus H^a\longrightarrow V_F^a,
\quad (g,h)\longmapsto F(g)v-v[a]h,
\]
where $F(g)$ denotes $F\otimes_Eg$, with its natural comparison
with suspension. Then $\Delta^a$ is an isomorphism for
$a\notin\{0,-2\}$, and
\[
\Delta^0\text{ is surjective},\quad \ker\Delta^0=k,
\qquad
\Delta^{-2}\text{ is injective},\quad \coker\Delta^{-2}=k.
\]
\end{lemma}
\begin{proof}
Applying $\sHom_E(X,-)$ to \eqref{eq:F-triangle} gives
\[
(H^{a-1})^2\xrightarrow{\varepsilon^{a-1}}W^{a-1}
\longrightarrow V_F^a\xrightarrow{p^a}(H^a)^2
\xrightarrow{\varepsilon^a}W^a,
\quad \varepsilon^a(g,h)=w[a](g-h).
\]
At degree zero, $\varepsilon^0:k^2\to k$ is the difference
map multiplied by $w\ne0$. Since $W^{-1}=0$, the map $p^0$
identifies $V_F^0$ with $k(1_X,1_X)$.
Its unique inverse image of $(1_X,1_X)$ is $v$.
The sequence and $(1_X,1_X)$ have internal degree zero.
Decomposing a representative of $v$ into homogeneous components,
and using uniqueness, shows that its degree-zero component
represents $v$. Fix an ordinary representative $\widetilde v$
of that degree.

For $a\notin\{0,-2,-3,1\}$, both adjacent $W$ spaces vanish,
so $p^a$ is an isomorphism. At $a=-3$, the equalities
$W^{-4}=H^{-3}=0$ give $V_F^{-3}=0$, again an isomorphism.
At $a=1$, surjectivity of $\varepsilon^0$ and $W^1=0$
give the same conclusion. At $a=-2$, the exact sequence is
$0\to W^{-3}\to V_F^{-2}\to0$, so $V_F^{-2}=k$ while
$(H^{-2})^2=0$.

Naturality of the bimodule projections in \eqref{eq:F-kernel}
and the equations $p_iv=1_X$ give
\begin{equation}\label{eq:difference-matrix}
p^a\Delta^a(g,h)=\bigl(T_1^a(g)-h,T_2^a(g)-h\bigr).
\end{equation}
If $a\ne0$ and $H^a\ne0$, Lemma~\ref{lem:weights} makes
$T_1^a-T_2^a$ multiplication by $1-2^{-m}$ for $a=5m>0$,
or by $1-2^{m+1}$ for $a=-5m-1$. These scalars are nonzero
for every indicated integer $m$. Subtracting the two rows of
\eqref{eq:difference-matrix} proves its invertibility.
If $H^a=0$ and $a\notin\{0,-2\}$, both sides are zero.
Thus all the asserted isomorphisms hold.
In degree zero, $\Delta^0(g,h)=(g-h)v$, which is surjective
with diagonal kernel $k$. In degree $-2$ it is $0\to k$.
\end{proof}

\subsection{A graded cone and its complete self-Hom groups}
We record the triangle calculation used for the cone, with its
exactness argument; compare \cite[Lemma~2.6]{Chen2026}.

\begin{lemma}\label{lem:orthogonal-triangle}
Let $\mathcal B\xrightarrow{u}\mathcal A\xrightarrow{j}
\mathcal C\xrightarrow{q}\mathcal B[1]$ be a triangle in a
triangulated category, with
$\Hom(\mathcal A,\mathcal B[a])=0$ for every integer $a$.
Set
\[
\delta^a(g,h)=gu-u[a]h:
\Hom(\mathcal A,\mathcal A[a])\oplus
\Hom(\mathcal B,\mathcal B[a])
\longrightarrow\Hom(\mathcal B,\mathcal A[a]).
\]
For every $a$ there is an exact sequence
\begin{equation}\label{eq:orthogonal-exact}
0\longrightarrow\coker\delta^{a-1}
\longrightarrow\Hom(\mathcal C,\mathcal C[a])
\longrightarrow\ker\delta^a\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
Use the shifted triangle with first two maps $u[a],j[a]$
and last map $(-1)^a q[a]$.
For $z:\mathcal C\to\mathcal C[a]$, exactness and
$\Hom(\mathcal A,\mathcal B[a+1])=0$ give
$g:\mathcal A\to\mathcal A[a]$ with $j[a]g=zj$.
The triangle axiom completes this to a morphism of triangles
with $h:\mathcal B\to\mathcal B[a]$ and
$h[1]q=(-1)^a q[a]z$. Two choices of either map differ by
a map factoring through an element of
$\Hom(\mathcal A,\mathcal B[a])=0$. Thus $(g,h)$ is unique,
and defines a homomorphism $\pi_a$ with image in $\ker\delta^a$.
Every pair in this kernel extends to a morphism of triangles,
so $\pi_a$ is onto that kernel.

For $c:\mathcal B\to\mathcal A[a-1]$, put
$\kappa_a(c)=j[a]c[1]q$. The adjacent products in the triangle
show that $\pi_a\kappa_a=0$ and
$\kappa_a\delta^{a-1}=0$.
If $\pi_a(z)=0$, then $zj=0$, so $z=bq$ for some
$b:\mathcal B[1]\to\mathcal C[a]$. The equality $q[a]z=0$
implies that $q[a]b$ factors through $u[1]$ by a map
$\mathcal A[1]\to\mathcal B[a+1]$. That map is zero by
orthogonality. Exactness therefore gives $b=j[a]c[1]$,
and $z=\kappa_a(c)$.

Finally, if $\kappa_a(c)=0$, exactness gives
$j[a]c[1]=tu[1]$ for some
$t:\mathcal A[1]\to\mathcal C[a]$. Orthogonality gives
$q[a]t=0$, so $t=j[a]x[1]$ for some
$x:\mathcal A\to\mathcal A[a-1]$. Hence
$j[a-1](c-xu)=0$, and
$c-xu=u[a-1]y$ for a map
$y:\mathcal B\to\mathcal B[a-1]$.
It follows that $c=\delta^{a-1}(x,-y)$.
These three exactness statements prove \eqref{eq:orthogonal-exact}.
\end{proof}

Choose an integer $\delta$ so that $F^+=F\langle\delta\rangle$
is supported in strictly positive internal degrees, and define
\[
\Lambda=\begin{pmatrix}E&0\\F^+&E\end{pmatrix}.
\]
Thus $\Lambda$ is positively graded and $\Lambda_0=k^8$.
Let $p$ be the primitive idempotent of $E$ supporting the
character $\chi$. Since $E$ is symmetric,
$\soc(Ep)=k\zeta\cong X$, and $\deg\zeta=9$.
Consequently
\[
j:X\langle\delta\rangle\longrightarrow
J_X:=Ep\langle\delta-9\rangle,
\qquad 1\longmapsto\zeta
\]
is a degree-zero embedding into a projective-injective module.
The chosen representative $\widetilde v$ becomes a degree-zero
map $X\langle\delta\rangle\to F^+\otimes_EX$.
Set
\begin{equation}\label{eq:graded-cone-module}
L=\frac{(F^+\otimes_EX)\oplus J_X}
 {\{(\widetilde v(x),-j(x)):x\in X\langle\delta\rangle\}},
\qquad Z=(X,L,\alpha),
\end{equation}
where $\alpha:F^+\otimes_EX\to L$ is induced by inclusion.
A triple $(X,L,\alpha)$ is a left $\Lambda$-module in the usual
block action. The graph in \eqref{eq:graded-cone-module} is
homogeneous, so $Z$ is graded. Its upper component is $X$.

\begin{lemma}\label{lem:cone-cohomology}
The module $Z$ is nonprojective and has a totally acyclic
projective resolution $P_Z$ with
\begin{equation}\label{eq:complete-support}
H^a\Hom_\Lambda(P_Z,Z)=
\begin{cases}k&a=-1,0,\\0&\text{otherwise}.
\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
We compute after forgetting internal degrees. Write $P$ for a
complete resolution of $X$ over $E$ with $P^1=Ep$ and
$d_P^0=j\epsilon$, where $\epsilon:P^0\to X$ is surjective.
Such a resolution is obtained by joining a projective resolution
to an injective coresolution beginning with $j$.
Tensoring with $F$ preserves its exactness and projectivity.
The stable map $v$ lifts to a cochain map $P\to F\otimes_EP$.
To prescribe the ordinary cokernel map $\widetilde v$, correct
any lift by a nullhomotopy: its error factors as
$X\to T\to F\otimes_EX$ with $T$ projective-injective.
Extend the first map across $X\hookrightarrow P^1$ and lift
the second through $F\otimes_EP^0\twoheadrightarrow F\otimes_EX$.
Their composite is the homotopy component
$s^1:P^1\to F\otimes_EP^0$.
The lift and correction can also be made with graded resolutions
and the internal shift $\delta$ in the lower column.

For the underlying triangular algebra define
\[
D_0(W)=(W,F\otimes_EW,1),\qquad D_1(W)=(0,W,0).
\]
These functors are exact and preserve projectives. For modules
$W,W'$ their Hom spaces are
\begin{align*}
\Hom_\Lambda(D_iW,D_iW')&=\Hom_E(W,W')\quad(i=0,1),\\
\Hom_\Lambda(D_0W,D_1W')&=0,\\
\Hom_\Lambda(D_1W,D_0W')&=\Hom_E(W,F\otimes_EW').
\end{align*}
Their complete-resolution columns are totally acyclic: Hom into
$\Lambda=D_0E\oplus D_1E$ reduces to Hom from $P$ into
$E$ or $F$, both injective $E$-modules, or to zero.
The lifted map induces $u:D_1P\to D_0P$.
Its cone $P_Z=\Cone(u)$ is exact and has projective terms;
applying $\Hom_\Lambda(-,\Lambda)$ to its degreewise split
cone sequence proves total acyclicity.

The upper cokernel of its differential in degree $-1$ is $X$.
For the lower cokernel, first divide by
$\im(F\otimes_Ed_P^{-1})$; the remaining relation is the image
of $P^0$ under $(\widetilde v\epsilon,-j\epsilon)$ in
$(F\otimes_EX)\oplus Ep$. Since $\epsilon$ is onto, this is
the graph relation in \eqref{eq:graded-cone-module}.
Thus $c^0(P_Z)=Z$. The upper-component functor sends projective
$\Lambda$-modules to projective $E$-modules. Since $X$ is
nonprojective, so is $Z$.

In the homotopy category of totally acyclic complexes, the
column identities give
\[
\Hom(D_0P,D_1P[a])=0,\quad
\Hom(D_iP,D_iP[a])=H^a,\quad
\Hom(D_1P,D_0P[a])=V_F^a.
\]
For a totally acyclic complex $P^\prime$ and a projective module $Q$,
$\Ext_\Lambda^1(c^j(P^\prime),Q)=0$ for every $j$, by
exactness of $\Hom_\Lambda(P^\prime,Q)$. Given a map on
cokernels, projectivity lifts it towards negative degrees.
Towards positive degrees, extend across
$0\to c^j(P^\prime)\to P^{\prime\,j+1}\to
c^{j+1}(P^\prime)\to0$ using the stated Ext vanishing,
then pass to the next cokernel and repeat. If the initial map
factors through a projective, the same extension and lifting
steps construct a nullhomotopy. Thus cokernels identify
homotopy classes with stable maps. In particular they identify
$\Hom(P_Z,P_Z[a])$ with $H^a\Hom_\Lambda(P_Z,Z)$.
Composition in the first column tensors a map with $F$;
composition in the second acts on its source. Hence the
$\delta^a$ in Lemma~\ref{lem:orthogonal-triangle} is precisely
$\Delta^a$. We obtain
\[
0\longrightarrow\coker\Delta^{a-1}
\longrightarrow H^a\Hom_\Lambda(P_Z,Z)
\longrightarrow\ker\Delta^a\longrightarrow0.
\]
Lemma~\ref{lem:difference} gives \eqref{eq:complete-support},
including its one-dimensional groups in degrees $-1$ and $0$.
\end{proof}

\subsection{The final symmetric algebra}
Choose an integer $\ell$ larger than every degree occurring in
$\Lambda$, and form
\[
\Sigma=\Lambda\ltimes D\Lambda,
\qquad
\deg D(\Lambda_j)=\ell-j,
\qquad U=\Sigma\otimes_\Lambda Z.
\]
The degree of $a\lambda b$ is the sum of the degrees of
$a,\lambda,b$, by the definition of the dual action.
Thus this is a positive grading with $\Sigma_0=\Lambda_0=k^8$.
The functional $(a,\lambda)\mapsto\lambda(1)$ is symmetrizing:
its value on $(a,\lambda)(b,\mu)$ is
$\mu(a)+\lambda(b)$, symmetric in the factors, and the pairing
is nondegenerate. It is homogeneous of degree $-\ell$.
The module $U$ inherits a grading from $Z$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:graded-pair}]
The following Hom and Ext groups use the underlying ungraded modules.
Put $I=D\Lambda\otimes_\Lambda P_Z$.
For every finite projective term there is a natural isomorphism
\[
D\Lambda\otimes_\Lambda P_Z^j
\cong D\Hom_\Lambda(P_Z^j,\Lambda).
\]
Multiplying these termwise identifications by $(-1)^j$ in degree
$j$ gives an isomorphism from $I$ to the dual complex of
$\Hom_\Lambda(P_Z,\Lambda)$ with the differentials of
Section~\ref{sec:conventions}. Total acyclicity
therefore makes $I$ exact. The induced complex
$\Sigma\otimes_\Lambda P_Z$ restricts to $P_Z\oplus I$;
it is exact, consists of projective $\Sigma$-modules, and has
cokernel $U$ in degree zero. Since $\Sigma$ is symmetric,
it is a complete resolution of $U$.

For $i>0$, adjunction on its projective-resolution part gives
\begin{equation}\label{eq:induced-Ext-split}
\Ext_\Sigma^i(U,U)
\cong\Ext_\Lambda^i(Z,Z)\oplus
\Ext_\Lambda^i(Z,D\Lambda\otimes_\Lambda Z).
\end{equation}
To compute the second summand, note that
$c^0(I)=D\Lambda\otimes_\Lambda Z$, so its injective
coresolution begins
\[
0\longrightarrow D\Lambda\otimes_\Lambda Z
\longrightarrow I^1\longrightarrow I^2\longrightarrow\cdots.
\]
For each $j$, finite projective duality gives
\[
\Hom_\Lambda(Z,I^j)\cong D\Hom_\Lambda(P_Z^j,Z).
\]
Multiplication by $(-1)^j$ gives a cochain isomorphism
\[
\Hom_\Lambda(Z,I)\cong D\Hom_\Lambda(P_Z,Z).
\]
Each dualized Hom complex has one finite-dimensional term per degree.
Taking cohomology yields
\begin{align*}
\Ext_\Lambda^i(Z,D\Lambda\otimes_\Lambda Z)
&\cong H^{i+1}\Hom_\Lambda(Z,I)\\
&\cong D H^{-i-1}\Hom_\Lambda(P_Z,Z).
\end{align*}
Both terms in \eqref{eq:induced-Ext-split} vanish for $i>0$
by \eqref{eq:complete-support}.

Finally, if $U$ were projective, applying
$\Lambda\otimes_\Sigma-$ to its split finite-free presentation
would make
$\Lambda\otimes_\Sigma U\cong Z$ projective over $\Lambda$.
This contradicts Lemma~\ref{lem:cone-cohomology}.
Thus $U$ is nonprojective and has all the asserted properties.
\end{proof}

\section{Presilting objects from internal shifts}\label{sec:bridge}
We first record the effect of forgetting an internal grading on stable
morphisms and extensions.

\begin{lemma}\label{lem:bridge-homogeneous}
Let $R$ be a finite-dimensional graded algebra, and let $V,W$ be finite
graded $R$-modules. There are natural decompositions
\begin{align}
\sHom_R(V,W)
&\cong\bigoplus_{a\in\mathbb Z}
       \sHom_{\gr R}(V,W\langle a\rangle),
       \label{eq:bridge-stable-decomposition}\\
\Ext_R^t(V,W)
&\cong\bigoplus_{a\in\mathbb Z}
       \Ext_{\gr R}^t(V,W\langle a\rangle)
       \qquad(t\ge0).
       \label{eq:bridge-ext-decomposition}
\end{align}
The Hom space on the left of \eqref{eq:bridge-stable-decomposition}
uses the underlying ungraded modules.
\end{lemma}

\begin{proof}
Every linear map between finite graded vector spaces has a unique
finite decomposition into homogeneous maps. If a map is $R$-linear,
each homogeneous component is $R$-linear, as follows by applying the
linearity identity to homogeneous elements of $R$ and comparing
degrees. This gives the corresponding decomposition of ordinary Hom.

The subspace of maps factoring through projectives is homogeneous.
Indeed, any such factorization can be taken through a finite free
module $R^m$. Decompose both maps of this factorization homogeneously.
The component of any specified total degree is the sum of the
composites with that total degree. Each composite factors through a
suitable internal shift of the graded free module $R^m$. Conversely,
forgetting a factorization through a graded projective gives an
ordinary projective factorization. Taking the quotient therefore
gives \eqref{eq:bridge-stable-decomposition}.

Choose a graded projective resolution of $V$, with finite-dimensional
terms and degree-zero differentials. Its underlying complex is an
ordinary projective resolution. The ordinary Hom complex into $W$
is the direct sum of its internal-degree subcomplexes. Direct sums
of vector spaces are exact, so cohomology commutes with this direct
sum. This proves \eqref{eq:bridge-ext-decomposition}.
\end{proof}

\begin{lemma}\label{lem:bridge-shifts}
Let $R$ be a finite-dimensional graded self-injective algebra. Suppose
that a finite graded module $U$ is nonprojective as an ordinary
module and satisfies $\Ext_R^t(U,U)=0$ for all $t>0$.
There is a graded indecomposable summand $N$ of $U$ such that the
objects
\[
N\langle a\rangle\qquad(a\in\mathbb Z)
\]
are nonzero, pairwise nonisomorphic indecomposables in
$\underline{\gr}R$, and
\begin{equation}\label{eq:bridge-positive-orthogonality}
\Hom_{\underline{\gr}R}
\bigl(N\langle a\rangle,N\langle b\rangle[t]\bigr)=0
\qquad(a,b\in\mathbb Z,\ t>0).
\end{equation}
\end{lemma}

\begin{proof}
The category of finite graded modules is Krull--Schmidt: its
endomorphism algebras are finite-dimensional and its idempotents
split. Decompose $U$ in that category. At least one indecomposable
summand $N$ is nonprojective after forgetting its grading, since
otherwise the underlying module $U$ would be projective. This $N$
is a direct summand of $U$ also in the ordinary module category;
hence $\Ext_R^t(N,N)=0$ for every $t>0$.

The graded endomorphism algebra of each $N\langle a\rangle$ is
local. An endomorphism factoring through a graded projective is a
nonunit, since an invertible such endomorphism would make
$N\langle a\rangle$ projective. The factorization ideal is
therefore contained in the radical of this local algebra. Its
quotient, the stable endomorphism algebra, is a nonzero local
algebra. Thus each shift is a nonzero indecomposable in the stable
category.

Suppose that two shifts are stably isomorphic. Choose degree-zero
maps $f:N\langle a\rangle\to N\langle b\rangle$ and $g$ in the
opposite direction representing inverse stable isomorphisms.
The differences $gf-1$ and $fg-1$ factor through graded projectives
and consequently lie in the respective radicals. Both $gf$ and
$fg$ are invertible. It follows that $f$ is an actual graded
isomorphism. The finite, nonempty degree support of $N$ would then
be invariant under translation by $a-b$. Comparing its least
degree gives $a=b$.

By Lemma~\ref{lem:bridge-homogeneous}, every summand of
\[
\Ext_R^t(N,N)
\cong\bigoplus_{c\in\mathbb Z}
\Ext_{\gr R}^t(N,N\langle c\rangle)
\]
vanishes for $t>0$. Shifting the source internally gives
\[
\Ext_{\gr R}^t(N\langle a\rangle,N\langle b\rangle)
\cong\Ext_{\gr R}^t(N,N\langle b-a\rangle)=0.
\]
In the stable category of the Frobenius category $\gr R$, positive
extensions are morphisms into positive suspensions. This proves
\eqref{eq:bridge-positive-orthogonality}.
\end{proof}

We apply these observations to the pair $(\Sigma,U)$ of
Proposition~\ref{prop:graded-pair}. Let $\ell$ be the total degree of its
homogeneous symmetrizing pairing. Nondegeneracy of this form pairs
$\Sigma_j$ with $\Sigma_{\ell-j}$, so
$\Sigma_j=0$ for $j>\ell$. Since $\Sigma_0=k^8$, the positive-degree
ideal is $\rad\Sigma$. Each primitive projective has simple top
in degree zero and simple socle in degree $\ell$: the homogeneous
symmetrizing pairing identifies it with the shifted dual of the
corresponding right projective, whose top lies in degree zero.

For a graded module $V$, write $V_{\le0}=V/V_{\ge1}$ for its
quotient supported in nonpositive degrees. Set
\begin{equation}\label{eq:bridge-tilting-object}
T=\bigoplus_{i=0}^{\ell-1}
       (\Sigma\langle-i\rangle)_{\le0},
\qquad
\Gamma=\End_{\underline{\gr}\Sigma}(T)^{\op}.
\end{equation}
The opposite in this definition gives left $\Gamma$-modules.

\begin{proposition}\label{prop:bridge-equivalence}
The algebra $\Gamma$ is finite-dimensional and basic, with
\begin{equation}\label{eq:bridge-rank-global}
n(\Gamma)=8\ell,\qquad \gldim\Gamma\le\ell-1.
\end{equation}
There is a triangle equivalence
\begin{equation}\label{eq:bridge-equivalence}
\mathcal F:\underline{\gr}\Sigma
\xrightarrow{\ \sim\ }\Db(\Gamma\text{-}\modu)
=\Kb(\Gamma\text{-}\proj).
\end{equation}
\end{proposition}

\begin{proof}
Yamaura's construction applies to a positively graded
self-injective algebra whose degree-zero algebra has finite global
dimension \cite[Theorems~3.3, 3.7 and~3.11]{Yamaura2013}.
We apply his right-module formulation to $\Sigma^{\op}$ and regard
the resulting right endomorphism-algebra modules as left modules
over the opposite algebra. Here the degree-zero algebra is semisimple.
In our shift convention,
his tilting object is precisely \eqref{eq:bridge-tilting-object}:
the further truncations with $i\ge\ell$ are whole projectives
and vanish stably. We verify the tilting property in this case.
The first syzygy of each summand
$(\Sigma\langle-i\rangle)_{\le0}$ is supported in positive
degrees. Its graded projective cover, and inductively every
further syzygy, has the same support property, because $\Sigma$
is positively graded. Thus, for $t>0$, both
\[
\Hom_{\gr\Sigma}(\Omega^t T,T)=0,
\qquad
\Hom_{\gr\Sigma}(T,\Omega^t T)=0.
\]
Since $[1]=\Omega^{-1}$ stably, this gives
$\Hom_{\underline{\gr}\Sigma}(T,T[t])=0$ for every $t\ne0$.

To prove generation, first observe that
$\Sigma_0=(\Sigma)_{\le0}$ is a summand of $T$.
Suppose inductively that all simples in degrees $0,-1,\ldots,-i+1$
belong to $\thick(T)$. There is an exact sequence
\[
0\longrightarrow K_i\longrightarrow
(\Sigma\langle-i\rangle)_{\le0}
\longrightarrow\Sigma_0\langle-i\rangle\longrightarrow0,
\]
where $K_i$ is supported in degrees $-i+1,\ldots,0$.
Its composition factors belong to $\thick(T)$ by induction.
The middle term is a summand of $T$ if $i<\ell$ and is a
projective if $i\ge\ell$. The associated triangle puts
$\Sigma_0\langle-i\rangle$ in $\thick(T)$. This proves the
claim in every nonpositive degree. For $s>0$, the homogeneous
symmetrizing form identifies the socle of
$\Sigma\langle s-\ell\rangle$ with $\Sigma_0\langle s\rangle$.
The quotient by this socle is supported in degrees strictly
below $s$. Induction on $s$, applied to the exact sequence
\[
0\longrightarrow\Sigma_0\langle s\rangle
\longrightarrow\Sigma\langle s-\ell\rangle
\longrightarrow Q_s\longrightarrow0,
\]
therefore puts all positive-degree simples in $\thick(T)$ as
well. Every finite graded module has a finite composition
series of shifted simples. Consequently
$\thick(T)=\underline{\gr}\Sigma$, and $T$ is tilting.
Yamaura's theorem now gives \eqref{eq:bridge-equivalence}.
We compute its endomorphism algebra to obtain the numerical bounds.

Choose the eight primitive idempotents $e_1,\ldots,e_8$ of
$\Sigma_0$. For $0\le i<\ell$, put
\[
T_{i,j}=(\Sigma e_j\langle-i\rangle)_{\le0}.
\]
Its top is the simple top of $\Sigma e_j$ in degree $-i$;
in particular, $T_{i,j}$ is indecomposable. The socle of its
projective cover $\Sigma e_j\langle-i\rangle$ lies in degree
$\ell-i>0$ and is removed by truncation. Thus $T_{i,j}$ is a
proper nonzero quotient of that indecomposable projective cover
and cannot be projective. The graded tops distinguish the pairs
$(i,j)$. The local-endomorphism argument in the proof of
Lemma~\ref{lem:bridge-shifts} shows that distinct such modules
remain distinct in the stable category. Hence $T$ is a basic
object with exactly $8\ell$ indecomposable summands.

The ordinary graded endomorphism algebra of $T$ agrees with its
stable endomorphism algebra
\cite[Proposition~3.6]{Yamaura2013}. In this case the vanishing of
projective factorizations can also be seen directly. Every
indecomposable graded projective has a simple socle in some
degree $a$, and its components in degrees greater than $a$ vanish.
If $a>0$, every degree-zero map from $T$ into that
projective is zero, since a nonzero image contains its socle,
whereas $T$ is supported in degrees at most zero. If $a\le0$,
every map from that projective to $T$ lifts to the projective
cover of $T$. All summands of this cover have socles in positive
degrees, and the source has no component in those degrees.
Every component of the lift is therefore zero. These two cases
annihilate every factorization through a graded projective.

For $T_i=(\Sigma\langle-i\rangle)_{\le0}$, a degree-zero map
$T_i\to T_j$ is determined by the image of its generator in
degree $-i$, and this image belongs to $\Sigma_{j-i}$.
Conversely, right multiplication by any element of
$\Sigma_{j-i}$ gives such a map: the elements of original
degree greater than $i$ are sent to elements of degree greater
than $j$ and vanish in the target truncation. Thus
\[
\Hom_{\gr\Sigma}(T_i,T_j)\cong\Sigma_{j-i},
\qquad \Sigma_a=0\ \ (a<0).
\]
With the opposite in \eqref{eq:bridge-tilting-object}, composition
is the usual multiplication in the upper triangular block algebra
\begin{equation}\label{eq:bridge-matrix-algebra}
\Gamma\cong
\begin{pmatrix}
\Sigma_0&\Sigma_1&\cdots&\Sigma_{\ell-1}\\
0&\Sigma_0&\cdots&\Sigma_{\ell-2}\\
\vdots&\ddots&\ddots&\vdots\\
0&\cdots&0&\Sigma_0
\end{pmatrix}.
\end{equation}
This also follows from \cite[Lemma~3.9]{Yamaura2013}.
Its radical consists of the strictly upper triangular blocks,
and its semisimple quotient is $k^{8\ell}$. Hence it is basic
and has $8\ell$ simple module types.

Number its block layers $0,\ldots,\ell-1$ in order. A left
indecomposable projective with top in layer $i$ is supported in
layers at most $i$, and its radical is supported in layers
strictly below $i$. More generally, if a module is supported
in layers at most $i$, its projective cover induces an
isomorphism in layer $i$: the diagonal algebra there is
semisimple and no higher layer acts on it. The kernel is
therefore supported below $i$. Iterating projective covers
shows that a simple in layer $i$ has projective dimension at
most $i$. The maximum over the simple modules gives
$\gldim\Gamma\le\ell-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed-category}]
Fix the pair of Proposition~\ref{prop:graded-pair} and the algebra
$\Gamma$ in \eqref{eq:bridge-tilting-object}. Choose $N$ as in
Lemma~\ref{lem:bridge-shifts}. For every $r\ge1$, define
\begin{equation}\label{eq:bridge-presilting}
P_r=\mathcal F\left(\bigoplus_{a=0}^{r-1}N\langle a\rangle\right).
\end{equation}
Equivalences preserve indecomposability and isomorphism classes,
so $P_r$ is basic with $r$ indecomposable summands. For $t>0$,
full faithfulness and compatibility with suspension identify
$\Hom(P_r,P_r[t])$ with the direct sum of the groups in
\eqref{eq:bridge-positive-orthogonality}, all of which vanish.
Thus $P_r$ is presilting. The algebra $\Gamma$ and the equivalence
are fixed throughout the construction.
\end{proof}

\section{From presilting complexes to selforthogonal modules}
\label{sec:transfer}

We use the complexes-as-modules construction of
\cite[\S\S2--3]{ChangTang2026}, keeping track of the difference between
the number of summands and the number of simple modules.
Throughout this section, $\Gamma$ is a finite-dimensional basic algebra
over a field $k$. Write
\[
 1=e_1+\cdots+e_n,\qquad n=n(\Gamma),
\]
where the $e_j$ are pairwise orthogonal primitive idempotents and the
modules $\Gamma e_j$ are pairwise nonisomorphic. Fix an integer $N\geq1$.
Let $R_N$ be the path algebra of
\[
 0\longrightarrow1\longrightarrow\cdots\longrightarrow N
\]
modulo all paths of length two, and set $A=\Gamma\otimes_k R_N$.
Paths are composed from right to left. A left $A$-module is a complex
of left $\Gamma$-modules supported in degrees $0,\ldots,N$; an arrow
acts as the corresponding differential. Morphisms are cochain maps,
and exact sequences are exact in each degree. We use
$X[r]^i=X^{i+r}$ and $d_{X[r]}^i=(-1)^r d_X^{i+r}$.

For a $\Gamma$-module $U$ and $0\leq i<N$, let $D_i(U)$ be the complex
with $U\xrightarrow{\id_U}U$ in degrees $i,i+1$ and zero elsewhere.
Let $S_N(U)$ have $U$ in degree $N$ and zero elsewhere.
If $U$ is projective over $\Gamma$, these are projective $A$-modules:
they are the external tensor products of $U$ with the indecomposable
projective $R_N$-modules.

The ideal
\[
 J=(\rad\Gamma)\otimes_k R_N+
       \Gamma\otimes_k\rad R_N
\]
is nilpotent, and $A/J\cong(\Gamma/\rad\Gamma)^{N+1}$ is semisimple.
Consequently $J=\rad A$ and
\begin{equation}\label{eq:transfer-simple-count}
 n(A)=(N+1)n.
\end{equation}

\begin{lemma}\label{lem:transfer-resolution}
Let $X$ be an $A$-module whose terms $X^i$ are projective over $\Gamma$.
Then $\pd_A X\leq N$.
\end{lemma}

\begin{proof}
Put
\[
 \mathcal Q(X)=\bigoplus_{i=0}^{N-1}D_i(X^i)\oplus S_N(X^N).
\]
In degree zero, map $\mathcal Q(X)^0=X^0$ identically to $X^0$.
In degree $i\geq1$, define
\[
 \mathcal Q(X)^i=X^{i-1}\oplus X^i\longrightarrow X^i,
 \qquad (u,v)\longmapsto d_X^{i-1}u+v.
\]
For $1\leq i<N$, the differential of $\mathcal Q(X)$ sends $(u,v)$
to $(v,0)$; in degree zero it sends $v$ to $(v,0)$, and the
differential out of degree $N$ is zero. The displayed maps therefore
form a surjective cochain map.
Its kernel is the complex $\rho X$ given by
\[
 (\rho X)^0=0,\qquad (\rho X)^i=X^{i-1}\quad(1\leq i\leq N),
 \qquad d_{\rho X}^i=-d_X^{i-1}\quad(1\leq i<N).
\]
Indeed, the kernel in degree $i$ consists of the pairs
$(u,-d_X^{i-1}u)$. Their images under the differential are
$(-d_X^{i-1}u,0)$, which correspond to $-d_X^{i-1}u$ in the next
kernel because $d_X^i d_X^{i-1}=0$. Thus
\begin{equation}\label{eq:transfer-syzygy}
 0\longrightarrow\rho X\longrightarrow\mathcal Q(X)
       \longrightarrow X\longrightarrow0
\end{equation}
is exact, with projective middle term. The terms of $\rho X$ are again
projective over $\Gamma$, so this construction can be iterated.
After $N$ iterations, $\rho^N X=S_N(X^0)$ is projective over $A$.
Splicing the resulting sequences gives the asserted resolution.
\end{proof}

\begin{lemma}\label{lem:transfer-ext}
For $X$ as in Lemma~\ref{lem:transfer-resolution}, every $A$-module $Y$
and every integer $r>0$, there is a natural isomorphism
\begin{equation}\label{eq:transfer-ext}
 \Ext_A^r(X,Y)\cong
 \Hom_{\mathsf K^b(\Gamma\text{-}\modu)}(X,Y[r]).
\end{equation}
\end{lemma}

\begin{proof}
An extension $0\to Y\to E\to X\to0$ splits over $\Gamma$ in each
degree, since each $X^i$ is projective. In such splittings the
differentials have the form
\[
 d_E^i=\begin{pmatrix}d_Y^i&f^i\\0&d_X^i\end{pmatrix},
 \qquad f^i:X^i\longrightarrow Y^{i+1}.
\]
The equation $d_E^{i+1}d_E^i=0$ says
$d_Y^{i+1}f^i+f^{i+1}d_X^i=0$, precisely the cochain-map condition
for $f:X\to Y[1]$. Changing the splitting by maps
$h^i:X^i\to Y^i$ changes $f^i$ by
$d_Y^i h^i-h^{i+1}d_X^i$, which is the homotopy boundary determined
by $-h$. Conversely, any map $X\to Y[1]$ gives the displayed block
differential and hence an extension; a homotopy gives an isomorphism
of the corresponding extensions inducing the identity on $X$ and $Y$.
These constructions respect Baer sums, pullbacks and pushouts. This
proves~\eqref{eq:transfer-ext} for $r=1$.

For $2\leq r\leq N$, successive applications of
\eqref{eq:transfer-syzygy} give
\[
 \Ext_A^r(X,Y)\cong\Ext_A^1(\rho^{r-1}X,Y)
 \cong\Hom_{\mathsf K^b(\Gamma\text{-}\modu)}
                      (\rho^{r-1}X,Y[1]).
\]
The complex $\rho^{r-1}X$ is the brutal truncation above degree $N$
of $X[-r+1]$, including the sign $(-1)^{r-1}$ in its differential.
Since $Y[1]^i=0$ for $i\geq N$, extending maps by zero identifies
the cochain maps from these two source complexes to $Y[1]$.
This identification also preserves homotopies. A degree-$i$ homotopy
component has target $Y[1]^{i-1}=Y^i$, so every component with
$i>N$ is zero; the possibly nonzero component in degree $N$ is
retained. The cochain-map and homotopy equations at the truncation
boundary therefore agree. It follows that the last Hom group is
\[
 \Hom_{\mathsf K^b(\Gamma\text{-}\modu)}(X[-r+1],Y[1])
 \cong\Hom_{\mathsf K^b(\Gamma\text{-}\modu)}(X,Y[r]).
\]
For $r>N$, the Ext group vanishes by
Lemma~\ref{lem:transfer-resolution}. The Hom group also vanishes:
$X$ is supported in $[0,N]$ and $Y[r]$ in $[-r,N-r]$, which are
disjoint. This proves the formula in all positive degrees.
\end{proof}

\begin{proposition}\label{prop:transfer-excess}
Let $P$ be a basic presilting object of
$\mathsf K^b(\Gamma\text{-}\proj)$, represented by a minimal complex
supported in degrees $0,\ldots,N$. Put
\begin{equation}\label{eq:transfer-module}
 Q=\bigoplus_{i=0}^{N-1}\bigoplus_{j=1}^{n}D_i(\Gamma e_j),
 \qquad V=P\oplus Q,
\end{equation}
where $P$ is viewed as an $A$-module. Then $V$ is a basic faithful
$A$-module and
\begin{equation}\label{eq:transfer-conclusions}
 \pd_A V\leq N,\qquad
 \Ext_A^r(V,V)=0\ (r>0),\qquad
 \sd(V)-n(A)=\sd(P)-n(\Gamma).
\end{equation}
If $\Gamma$ has finite global dimension, then
\begin{equation}\label{eq:transfer-global-dimension}
 \gldim A\leq\gldim\Gamma+N<\infty.
\end{equation}
\end{proposition}

\begin{proof}
Write $P=P_1\oplus\cdots\oplus P_s$, with pairwise nonisomorphic
indecomposable minimal projective complexes. Every bounded projective complex has a minimal representative,
obtained by splitting off contractible pairs.

Each $P_a$ remains indecomposable as an $A$-module. Indeed, an
$A$-module decomposition is a cochain-level decomposition, and both
summands would still be minimal projective complexes. A nonzero
minimal bounded projective complex cannot be contractible: a
contracting homotopy would express every identity component as a
sum of composites involving radical differentials, placing that
identity in the radical of its endomorphism ring. Thus two nonzero
cochain summands would give two nonzero summands in the homotopy
category, contradicting the indecomposability of $P_a$. An
$A$-isomorphism $P_a\cong P_b$ is a cochain isomorphism, so the
$P_a$ also remain pairwise nonisomorphic.

Each disk $D_i(\Gamma e_j)$ has endomorphism ring
$\End_\Gamma(\Gamma e_j)$, which is local. Hence it is indecomposable.
The support determines $i$, and the module in either nonzero degree
determines $j$. The disks in~\eqref{eq:transfer-module} are therefore
pairwise nonisomorphic. Each is contractible, whereas each $P_a$
is nonzero in the homotopy category, so no disk is isomorphic to a
$P_a$. Consequently $V$ is basic and
\[
 \sd(V)=s+Nn.
\]
Together with~\eqref{eq:transfer-simple-count}, this gives the last
identity in~\eqref{eq:transfer-conclusions}.

Lemma~\ref{lem:transfer-resolution} gives $\pd_A P\leq N$, and
$Q$ is projective over $A$. For $r>0$, Lemma~\ref{lem:transfer-ext}
and the presilting property give $\Ext_A^r(P,P)=0$. The same lemma
gives $\Ext_A^r(P,Q)=0$ because the underlying complex $Q$ is
contractible. Projectivity of $Q$ gives
$\Ext_A^r(Q,P)=\Ext_A^r(Q,Q)=0$. These four vanishings prove the
selforthogonality of $V$ and the stated bound on its projective
dimension.

For faithfulness, let $\varepsilon_i$ be the vertex idempotents of
$R_N$ and put $\varepsilon=\sum_{i=0}^{N-1}\varepsilon_i$.
Then $Q\cong\Gamma\otimes_k R_N\varepsilon$.
If an element of $R_N$ annihilates $R_N\varepsilon$, multiplying it
by each $\varepsilon_i$ for $i<N$ shows from the path basis that
only its $\varepsilon_N$ coefficient can remain. Multiplication by
the arrow $N-1\to N$, which belongs to $R_N\varepsilon$, makes
that coefficient zero as well. Thus $R_N\varepsilon$ is faithful.
The tensor product over $k$ of its faithful representation with the
faithful regular representation of $\Gamma$ is faithful. Hence
$Q$, and therefore $V$, is faithful over $A$.

Finally, every simple $A$-module is $S\otimes_k L_i$, where $S$ is
a simple $\Gamma$-module and $L_i$ is the vertex simple of $R_N$
at $i$. The radical of the projective $R_N\varepsilon_i$ is
$L_{i+1}$ for $i<N$, and $L_N$ is projective. Iteration gives
$\pd_{R_N}L_i\leq N-i$. If $g=\gldim\Gamma<\infty$, tensoring
a projective resolution of $S$ of length at most $g$ with one of
$L_i$ of length at most $N-i$, and totalizing, gives a projective
$A$-resolution of $S\otimes_k L_i$ of length at most $g+N-i$.
Exactness follows because tensoring over a field is exact. Bounding
the projective dimensions of all simple modules proves
\eqref{eq:transfer-global-dimension}.
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the algebra $\Gamma$ from Theorem~\ref{thm:fixed-category},
and write $n=n(\Gamma)$. Given $d\ge1$, choose a basic presilting
object with exactly $n+d$ indecomposable summands. Replace its
summands by minimal bounded complexes of projective $\Gamma$-modules.
Their direct sum has finite support. A common cohomological shift
places this support in $[0,N]$ for some $N\ge1$, without changing
its indecomposable summands or its positive self-Hom groups.
Denote the resulting complex by $P_d$.

Apply Proposition~\ref{prop:transfer-excess} to $P_d$ and put
\[
 A_d=\Gamma\otimes_k R_N,\qquad
 M_d=P_d\oplus
 \bigoplus_{i=0}^{N-1}\bigoplus_{j=1}^{n}D_i(\Gamma e_j).
\]
These are finite-dimensional. The proposition gives a basic faithful
module $M_d$ containing the displayed faithful projective summand,
with
\[
 \pd_{A_d}M_d\le N,\qquad
 \Ext_{A_d}^r(M_d,M_d)=0\quad(r>0),\qquad
 \gldim A_d\le\gldim\Gamma+N<\infty.
\]
Finally,
\[
 \sd(M_d)=(n+d)+Nn=(N+1)n+d=n(A_d)+d.
\]
Thus the claimed excess is exactly $d$ for every positive integer $d$.
\end{proof}

\noindent
Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\end{document}